\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Junctions and determinant coefficients]{A quantitative obstruction to branching at a spatial convex hull volume maximum}
\begin{abstract}
We show that a balanced junction of a maximizing spatial
tree forces determinant coefficients of magnitude at least
two in arbitrarily fine inscribed approximations. With
length one the weighted excess over magnitude one has
lower limit at least $1/(48\pi)$. The estimate sums the
three translation derivatives and uses the variance of
lengths in three planar projections. A planar graph test
then excludes a three-arm maximizer admitting boundary
triangulations that follow the vertices of each arm in
order. The test is sufficient.
\end{abstract}
\maketitle

\section{A cut at a junction}
Consider $W(E)=6\vol_3(\conv E)$ on compact connected
sets of Hausdorff length one in $\R^3$, with maximum
$M$. This is the connected version of the volume problem
of \cite[II.4]{K}. We have
$M\ge1/(3\sqrt3\pi)$ from the one-turn helix.
By \cite{Leaves} a maximizer can be chosen to be an
embedded tree with at most four leaves and rectifiable
arcs with tangents of bounded variation. Its junctions
are trivalent and balanced.

Take such a maximizing tree and a junction $o$.
The three closed branches $E_1,E_2,E_3$ meet at $o$
and have outgoing unit tangents $u_1,u_2,u_3$ there,
with $\sum u_a=0$. Translate $o$ to zero.
Subdivide the arcs with mesh tending to zero, including
all junctions, and replace the pieces by their chords
$v_i$, oriented away from $o$. Form the convex hull
of the sampled sites \emph{other than} $o$. It tends
to the full hull because the nearest samples approach
$o$. We omit $o$ even if it is a boundary point, so
each retained site belongs to a unique branch.

Triangulate the hull boundary using only extreme sites.
Give a sample $p$ the branch indicator $b_a(p)$ and the
indicator $s_i(p)$ of the path from the root to $p$
using edge $i$. Thus $p=\sum_i s_i(p)v_i$. For scalar
functions $f,g,h$ on the samples write
\[
 [f,g,h]=\sum_{(p,q,r)}\det
 \begin{pmatrix}f(p)&g(p)&h(p)\\f(q)&g(q)&h(q)\\
 f(r)&g(r)&h(r)\end{pmatrix}
\]
with the sum over outward triangles. Define
\[
 c_{aij}=[b_a,s_i,s_j],\qquad
 m_{ij}=\max_a|c_{aij}|,\qquad
 \Delta=\sum_{i<j}(m_{ij}-1)_+|v_i\times v_j|.
\]
The coefficients are integers. Since
$[1,g,h]=0$ by edge cancellation, $\sum_a c_{aij}=0$.
These are translation coefficients at the fixed junction,
as distinguished from the coefficients of triples of
ordinary tree steps used in \cite{Cuts}.

\begin{theorem}\label{main}
At any such junction and for every sequence of the
indicated subdivisions and triangulations,
\[
                         \liminf\Delta\ge\frac1{48\pi}.
\]
\end{theorem}
In particular a sequence with coefficients all in
$\{-1,0,1\}$ is impossible. The result makes no assertion
that such a sequence always exists. We give a sufficient
geometric condition in the last section.

\section{Translation pressure}
For branch $a$ translated by $w$ with the others fixed,
let $G_a(w)$ be six times the resulting hull volume,
including $o$ on both sides of the cut. This function
is convex along each line. Indeed the projection along
the motion is unchanged and the upper end of each fibre
is a maximum of affine functions over fixed barycentric
representations. The lower end is a minimum. Integrate
their difference.

\begin{lemma}\label{gradient}
On the sample hull let $g_a$ be the gradient at zero of
the oriented sum of triangle determinants when branch
$a$ is translated. Then
\[
          g_a=\sum_{i<j}c_{aij}(v_i\times v_j)
                      \longrightarrow 3M u_a .
\]
\end{lemma}
\begin{proof}
The equality follows by multilinearity or expansion
in the columns $(b_a,s_i,s_j)$. As in \cite{Strain},
the oriented sum is locally a lower bound with equality
at zero. Cone to an interior point and use injectivity
of sufficiently small piecewise affine deformations
of the solid triangulation. By convexity the affine
tangent bound holds globally for the translated sample
hull. The gradients stay bounded by testing both signs
of three coordinate vectors. For fixed $w$, sample hull
volumes converge to $G_a(w)$, including both copies of
$o$ in the limit. Hence any limit $g$ satisfies
\[
       M+g\cdot w\le G_a(w)\le M(1+|w|)^3.
\]
The last inequality uses a connecting segment.
Thus $|g|\le3M$. Take $w=-tu_a$ and delete the first length $t$ of
the translated branch, joining the new end to $o$ at
cost $o(t)$. This leaves length at most $1-t+o(t)$.
The deleted piece lies within $o(t)$ of the segment
from $-tu_a$ to zero by the outgoing tangent limit.
The midpoint of the other two arms at arclength $2t$
is $t(u_b+u_c)+o(t)=-tu_a+o(t)$. Thus the whole segment
is within $o(t)$ of the new hull. The volume error is
$o(t)$ by comparison with a dilation about an interior
ball of fixed radius. We obtain
$G_a(-tu_a)\le M-3Mt+o(t)$, so $g\cdot u_a\ge3M$.
This identifies every limit as claimed.
\end{proof}

\section{Three projections}
Let $z_1,z_2,z_3$ be the cyclic differences
$(u_2-u_3)/\sqrt3,(u_3-u_1)/\sqrt3,(u_1-u_2)/\sqrt3$.
They are unit vectors summing to zero. For any vector $w$
the range of the three numbers $u_a\cdot w$ is
\[
                    \frac{\sqrt3}{2}\sum_a |z_a\cdot w|.
\]
For any three zero-sum coefficients bounded in magnitude
by $m$, their scalar product with the three numbers is
at most $m$ times this range, by subtracting the median.
As the range is at most $\sqrt3|w|$, Lemma~\ref{gradient}
gives on each subdivision
\[
  \sum_a u_a\cdot g_a
  \le \frac{\sqrt3}{2}\sum_a\sum_{i<j}|\det(z_a,v_i,v_j)|
                               +\sqrt3\Delta .
\]

Write $\mu$ for the distribution of unit tangents $U$
under length measure, and $S_a=\int |z_a\times U|\,d\mu$.
The pair sum at $z_a$ is bounded by
$\frac12\iint|\det(z_a,U,V)|\,d\mu(U)d\mu(V)$ since
each chord is the integral of tangents on its interval.
By the absolute sine Fourier estimate of \cite[Section 5]{Strain}
this is at most $S_a^2/\pi$. We now improve the direct
Cauchy estimate $\sum S_a^2\le2$.

\begin{lemma}
One has $\sum_a S_a^2\le47/24$.
\end{lemma}
\begin{proof}
Set $X_a=z_a\cdot U$, $Y_a=\sqrt{1-X_a^2}$ and
$R=\sum_a X_a^2$. By isotropy
$\int UU^t\,d\mu=I/3$, obtained by differentiating the
normalized volume under linear maps \cite{Strain}.
Thus $\mathbb E X_a^2=1/3$ and $\mathbb E R=1$.
Since $\sum_a X_a=0$ we have $2\sum_a X_a^4=R^2$, so
\[
 \sum_a\operatorname{Var}(X_a^2)
                 =\tfrac12\mathbb E R^2-1/3\ge1/6 .
\]
On $[0,1]$ squaring is two-Lipschitz. By the independent
copy formula for variance,
$\operatorname{Var}(X_a^2)=\operatorname{Var}(Y_a^2)
\le4\operatorname{Var}(Y_a)$. Summing gives
$1/6\le4(2-\sum_a S_a^2)$.
\end{proof}

Taking lower limits in the pressure inequality gives
\[
        \frac{\sqrt3}{\pi}\le9M
          \le\frac{\sqrt3}{2\pi}\frac{47}{24}
                         +\sqrt3\liminf\Delta .
\]
This proves Theorem~\ref{main}.

\section{A planar obstruction}
To interpret a coefficient, insert a formal edge
immediately before branch $a$, with all its sites
descended from that edge. Its indicator is $b_a$.
Cut it together with edges $i,j$. This gives four
components, assigning four colours to the hull vertices.
Components without hull labels are allowed.

\begin{lemma}\label{colour}
If any colour is absent or at least three colour classes
induce connected graphs in the boundary triangulation,
then $|c_{aij}|\le1$.
\end{lemma}
\begin{proof}
Contracting the components gives a rooted tree on four
vertices. The three path indicators, together with the
constant one, give a unimodular matrix of values on
these vertices. Indeed order parents before children
and index edges by their children. Since a constant
column in the bracket gives zero, the absolute coefficient
equals the absolute bracket of the indicators of any
three distinct colours. This follows also by subtracting
the fourth row from each of the other three. Absence
of any colour therefore gives zero.

For three connected colours the bracket counts oriented
triangles using those colours once each, with signs.
In each such triangle draw a new centre joined to its
three corners. Contract disjoint spanning trees of
the three colour classes in the sphere. The new centres
and these three contracted vertices contain a planar
$K_{3,r}$ with $r$ the number of these triangles.
Thus $r\le2$ by the bipartite planar edge bound. With
two centres the three two-edge paths between them
have opposite cyclic orders at their ends by separation
in the sphere. Hence the two signs cancel, since the
cyclic orders at the centres were unchanged. This proves
the lemma.
\end{proof}

\begin{corollary}
A three-arm maximizing tree cannot have a sequence of
subdivisions as in Theorem~\ref{main} in which the hull
vertices of each arm, read in arm order, form a path of
the chosen boundary triangulation, allowing a single
vertex or an empty list.
\end{corollary}
\begin{proof}
Every component away from the root after the three cuts
is an interval on one arm, including the possibility of
a terminal interval. Its hull vertices therefore form a
connected set if nonempty. Lemma~\ref{colour} applies
to all coefficients, contradicting Theorem~\ref{main}.
\end{proof}

Thus a branching candidate must have substantial weighted
contributions from cuts with at least two disconnected
colours. The projection estimate alone does not exclude
these cuts. In particular a tree drawing gives no automatic
adjacency of consecutive arm vertices on the hull.

The accompanying \texttt{Item20Tripod.lean} checks
range, fourth moment, variance and pressure inequalities,
including the numerical obstruction. The limiting
gradient, geometric and topological arguments are written
proofs.


\begin{thebibliography}{9}
\bibitem{Leaves} P. Gaur, At most four leaves for a spatial hull
volume maximizer, manuscript (2026), Paper 071.
\bibitem{Strain} P. Gaur, Length transfers and tangent directions
at a spatial convex hull volume maximum, manuscript (2026), Paper 084.
\bibitem{Cuts} P. Gaur, Cut inequalities and a finite list of
three-forms for six connected segments, manuscript (2026), Paper 058.
\bibitem{K}  Polyominoes with maximum convex hull:
a diploma thesis and beyond, \href{https://arxiv.org/abs/2612.18485}{arXiv:2612.18485} (2026).
\end{thebibliography}
\end{document}